\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,top=0.91in,bottom=0.91in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,xcolor,tikz}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{184B74}
\definecolor{ink}{HTML}{193752}
\definecolor{rust}{HTML}{A03816}
\definecolor{pine}{HTML}{00685F}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={How Recoverable Is Bounded Additive Noise?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\risk}{\mathcal R}

\newcommand{\ind}{\mathbf 1}

\setlist{itemsep=2pt,topsep=4pt}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}
\title{\vspace{-1.8em}How Recoverable Is Bounded Additive Noise?}
\author{Ryan Saklad}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
\noindent
An unknown point in the closed Euclidean unit ball is observed once
with additive error. Among centered error laws of second moment $a>0$
and radius at most $L$, how small can the worst squared error of a
decoder that knows the law be? For $1<L<2$, exact recovery is possible
if $a>L(2-L)$. At equality the infimum risk is zero but no law attains it.
Below this threshold, put $\gamma=L(2-L)-a$ and $p=(d-1)/(d+1)$.
The infimum has order $\min\{\gamma,a\gamma^p\}$ uniformly in both
parameters, with constants depending only on dimension $d$.
For fixed $L$ the risk is asymptotic to $\gamma$ at the threshold.
A budget of $N\ge3$ possible errors replaces $\gamma^p$ by
$\max\{\gamma^p,1/N\}$. For two errors with $1<L<2$ and $0<a\le L(2-L)$ the exact infimum is
$a/(1+\min\{1,2\sqrt a\})$. The proof uses a local symmetry of the observation
and controls pairs of almost distinguishable errors by covering
the possible centers of a common observation ball.
\end{abstract}

\section{Choosing a law that can be decoded}\label{sec:question}

Suppose a device must add a random offset to a measurement.
The offset has mean zero, a specified mean squared size, and a hard
amplitude limit. The person reconstructing the measurement knows the
distribution but never sees the offset. How much of the prescribed
error can the device make recognizable from a single reading?

Here is a puzzle on the line. The signal belongs to $[-1,1]$ and
the offset takes values $-1/2$ and $3/2$ with probabilities $3/4$
and $1/4$. The sets of possible readings meet at $1/2$. A reading
there can mean either endpoint of the signal interval. This single
ambiguity forces positive worst-case risk. Now move the left offset
slightly to the left, adjusting the probabilities to keep the mean zero.
The reading intervals separate and the error
becomes exactly correctable. This raises the second moment. To pay
back the increase, transfer a small equal amount of probability from
each endpoint to their midpoint. The mean stays fixed. The resulting
law now has the original second moment, yet its worst-case risk can
be made arbitrarily small.

\subsection{The experiment}

Let $K$ be the closed unit ball of $\R^d$, $d\ge1$. The observation is
$Y=x+Z$ with $x\in K$ and $Z$ of law $P$. For a Borel rule
$f:\R^d\to\R^d$ define
\[
 R(P,f)=\sup_{x\in K}\E_P\|f(x+Z)-x\|^2,
 \qquad R(P)=\inf_f R(P,f).
\]
Projection onto $K$ can only improve the loss, so rules with values
in $K$ suffice. A law is \emph{admissible} at $(L,a)$ if
\[
 \E Z=0,\qquad \E\|Z\|^2=a,\qquad \|Z\|\le L\quad\text{almost surely}.
\]
Unless stated otherwise, $L>0$ and $0<a\le L^2$. At $a=0$ the only
law is the point mass at zero and the problem is trivial.
Write
\[
 \risk_d(L,a)=\inf_{P\ {\rm admissible}}R(P),\qquad
 \risk_{d,N}(L,a)=\inf_{\substack{P\ {\rm admissible}\\
                      |\operatorname{supp} P|\le N}}R(P)\quad(N\ge2).
\]
The decoder is chosen separately for each law. The second moment must
be met exactly. Under an upper bound alone one could always choose
zero noise.

There is an equivalent coding problem. Transmit a centered random vector
$Z$ with average energy $a$ and peak amplitude at most $L$ through
an unknown translation $x$ of norm at most one. A decoder $\widehat Z(Y)$
of the transmitted vector corresponds to $f(Y)=Y-\widehat Z(Y)$.
The two losses agree pointwise. The translation can be chosen in
response to the law and decoder, and must be held fixed while the
loss is averaged over the transmitted vector.

\subsection{Results}

Write $u\asymp_d v$ if $c_d v\le u\le C_d v$ for positive,
finite constants depending only on dimension. We use $b_+=\max(b,0)$.

\begin{theorem}[Zero risk and its attainment]\label{thm:threshold}
For $d\ge1$, $L>0$ and $0<a\le L^2$,
\begin{align*}
 \risk_d(L,a)=0
 &\quad\Longleftrightarrow\quad L>1,\quad a\ge L(2-L),\\
 \text{some admissible law permits exact recovery}
 &\quad\Longleftrightarrow\quad L>1,\quad a>L(2-L).
\end{align*}
If $L\le1$, then $a/2\le\risk_d(L,a)\le a$.
\end{theorem}

The only nontrivial transition for positive $a$ is therefore at
$1<L<2$. In this range define
\[
 \Delta=2-L,\qquad \gamma=L\Delta-a,\qquad p=\frac{d-1}{d+1}.
\]
There are two different shortfalls. The difference $\Delta$ is in units
of length, while $\gamma$ measures the energy still needed to reach the
recovery threshold.

\begin{theorem}[Risk below the threshold]\label{thm:rates}
For all $d\ge1$, $1<L<2$ and $0<a<L(2-L)$,
\begin{equation}\label{eq:rate}
 \risk_d(L,a)\asymp_d\min\{\gamma,\,a\gamma^p\}.
\end{equation}
The upper bound $\risk_d(L,a)\le\min\{\gamma,a\}$ holds with constant one.
\end{theorem}

\begin{theorem}[First-order cost of the missing energy]\label{thm:sharp}
Fix $d\ge1$ and $0<\xi\le1/2$. There are $C,\delta>0$ depending
only on $d,\xi$ such that for $1+\xi\le L\le2-\xi$ and
$0<\gamma=L(2-L)-a\le\delta$,
\begin{equation}\label{eq:sharp}
 0\le \gamma-\risk_d(L,a)\le C\gamma^{\,1+1/(2d+4)} .
\end{equation}
In particular, the leading coefficient for fixed $L$ is one.
\end{theorem}

Figure~\ref{fig:regions} illustrates the two transitions.
The crossover in \eqref{eq:rate} occurs at
$\gamma=a^{(d+1)/2}$. On the side $\gamma\le a^{(d+1)/2}$
three possible offsets suffice for the optimal order. On the
other side, in dimensions $d\ge2$, spreading the errors over a small
spherical cap gives the angular rate. Section~\ref{sec:finite} quantifies
the benefit of each
additional offset and gives a separate exact formula when only two
are available. For example, in dimension three the two costs are
$\gamma$ and $a\sqrt\gamma$. At $\gamma=a$ and small $a$,
allowing order $a^{-1/2}$ offsets reduces the risk from order $a$
for a fixed alphabet to order $a^{3/2}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=2.65cm,y=2.6cm]
  \fill[black!7] (0,0) rectangle (2,1);
  \fill[pine!16] (1,1) rectangle (2,0);
  \fill[link!14] (0,0) plot[domain=0:1,samples=40] (\x,{\x*\x})
    plot[domain=1:2,samples=40] (\x,{\x*(2-\x)}) -- cycle;
  \draw[ink] plot[domain=0:1,samples=40] (\x,{\x*\x});
  \draw[rust,thick] plot[domain=1:2,samples=40] (\x,{\x*(2-\x)});
  \draw[gray,dashed] (1,0)--(1,1);
  \draw[->] (0,0)--(2.13,0) node[right] {$L$};
  \draw[->] (0,0)--(0,1.18) node[above] {$a$};
  \draw[ink] (0,1)--(-.04,1) node[left] {$1$};
  \foreach \i in {1,2}\draw (\i,0)--(\i,-.038) node[below] {$\i$};
  \node[font=\footnotesize,black!70] at (.40,.72) {infeasible};
  \node[ink,font=\footnotesize] at (1.17,.24) {positive risk};
  \node[pine,font=\footnotesize] at (1.77,.80) {exact};
  \fill[ink] (1,1) circle (1.5pt);
  \node[font=\footnotesize,rust,anchor=west] (a) at (1.18,1.12) {$\gamma=0$};
  \draw[rust,->] (a.south)--(1.50,.77);
 \end{scope}
 \begin{scope}[xshift=7.4cm,x=5.25cm,y=2.6cm]
  \fill[pine!16] (0,0) rectangle (1,1);
  \fill[rust!15] (0,0) -- (0,1) plot[domain=0:1,samples=45] (\x,{1-\x*\x}) -- cycle;
  \fill[link!15] (0,0)--(0,.618) plot[domain=0:1,samples=45]
    (\x,{(sqrt(5-4*\x*\x)-1)/2}) -- cycle;
  \draw[rust,thick] plot[domain=0:1,samples=45] (\x,{1-\x*\x});
  \draw[link,dashed] plot[domain=0:1,samples=45] (\x,{(sqrt(5-4*\x*\x)-1)/2});
  \draw[->] (0,0)--(1.07,0) node[right] {$L$};
  \draw[->] (0,0)--(0,1.18) node[above] {$a$};
  \draw (0,1)--(-.02,1) node[left] {$1$};
  \draw (0,0)--(0,-.038) node[below] {$1$};
  \draw (1,0)--(1,-.038) node[below] {$2$};
  \node[rust] at (.22,.76) {$\gamma$};
  \node[ink] at (.36,.29) {$a\sqrt{\gamma}$};
  \node[pine,font=\footnotesize] at (.80,.80) {exact};
 \end{scope}
\end{tikzpicture}
\caption{Left, the recovery threshold for $0<a\le1$. On the red curve
with $L>1$, zero risk is approached but never attained. The filled
point $(1,1)$ has positive risk. Right, the two risk orders for $d=3$
on $1<L<2$. The dashed curve is $\gamma=a^2$.}
\label{fig:regions}
\end{figure}

\subsection{Why this experiment differs from a packing problem}

For a finite set of errors, exact recovery amounts to disjoint
translates of $K$. This is the confusability criterion of
zero-error communication \cite[p.~9]{shannon1956zero} and the
usual geometry of unique decoding in Euclidean space
\cite[\S I]{zhang}. For a general law there is an additional
measure-theoretic point. Two individual translates may be null
events. Lemma~\ref{lem:fixed} shows that even infimum risk zero
forces a strictly separated support.

A particularly close antecedent is the interpretation of the
Gaussian arbitrarily varying channel by Csisz\'ar and Narayan
\cite[Theorem~2 and the discussion after (1.5)]{csiszar}. They
allow intersections, provided each fixed translation causes
decoding errors on a vanishing fraction of codewords, and ask for
the exponential growth rate of the code size. Here the dimension
is fixed and the message probabilities can be highly unequal.
The penalty for an error depends on the distance between the two
possible signals. This makes closely spaced offsets useful.
If they are hard to tell apart, the decoder can still afford to
subtract the same representative for all of them. The converse
must show when this shortcut becomes too expensive.

Questions about the choice of additive noise have several
quantifiers. Ernst, Kagan and Rogers \cite{ernst} seek a noise law
that maximizes the error of predicting a prescribed random variable.
Bayram and Gezici \cite{bayram} study noise added to a detector in
a composite testing problem. Conversely, classical minimax theory on
restricted parameter spaces fixes the error law---typically Gaussian---and
studies the minimax risk and the support of least favorable priors on
the signal ball \cite{ghosh1964,bickel1981,casella1981,kempthorne1987,berry1990,dlm1990,marchand2004,barletta2026}.
Here the uncertainty is a bounded point and the error law and decision
rule are chosen together, with no regularity, symmetry or lower bound
on the support probabilities.

\section{When the reading determines the error}\label{sec:threshold}

\begin{lemma}[Interchanging two errors]\label{lem:swap}
Let $P$ be any probability law on $\R^d$ and let $S$ be a Borel set
in a closed ball of radius one. Write $m=P(S)$. Then
\begin{equation}\label{eq:swap}
 \iint_{S\times S}\|z-w\|^2\,dP(z)dP(w)\le4m R(P).
\end{equation}
For $m>0$ and $\bar z=m^{-1}\int_S z\,dP(z)$ this gives
$\int_S\|z-\bar z\|^2\,dP(z)\le2 R(P)$.
\end{lemma}
\begin{proof}
If $S\subset c+K$ and $z,w\in S$, both $z-c$ and $w-c$ are possible
signals. With errors $w,z$, respectively, they give the same
observation $y=z+w-c$. Thus
\[
 \|z-w\|^2\le 2\|f(y)-(z-c)\|^2+2\|f(y)-(w-c)\|^2.
\]
Integrate over $S\times S$. Each loss integrates to at most
$m R(P,f)$ by fixing the signal first. Take the infimum over
rules. Expanding the square gives the last assertion.
\end{proof}

This interchange is the additive symmetrization used by
Csisz\'ar and Narayan \cite[Appendix, p.~23]{csiszar}, who credit
Blackwell, Breiman and Thomasian \cite{bbt}. In estimation terms
it uses an independent draw from the restricted error law as a
signal after translation. Compare the iid sum prior of Akyol,
Viswanatha and Rose \cite[Corollary~1, (15)]{akyol}.
In \eqref{eq:swap} the restriction keeps its original mass.
Thus the same risk bound controls the integrated dispersion of
even a very small part of the law.

\begin{lemma}[The cost of an ambiguous reading]\label{lem:pair}
Suppose $u,v$ are two atoms of the error law, of probabilities $p,q>0$
and separation $D=\|u-v\|\le2$. Then
\[
 R(P)\ge\frac{D^2pq}{(\sqrt p+\sqrt q)^2}.
\]
Equality holds if $p+q=1$ and $1<D\le2$.
\end{lemma}
\begin{proof}
The signals $(v-u)/2$ and $(u-v)/2$ give the same reading $(u+v)/2$
on their respective errors $u,v$. If a rule has risk at most $R$, its
answer there lies within $\sqrt{R/p}$ and $\sqrt{R/q}$ of the two
signals. The triangle inequality yields the bound.

For equality, keep the unique feasible candidate among $y-u,y-v$
when there is one. If both are feasible, use
\[
 f(y)=\frac{\sqrt p\,(y-u)+\sqrt q\,(y-v)}{\sqrt p+\sqrt q}.
\]
Use zero off both observation sets. For a fixed signal $x$, ambiguity
at both displacements would require both $x+(v-u)$ and $x-(v-u)$ in
the unit ball, impossible since $2D>2$. Thus at most one atom
contributes risk, and the displayed weights give the claimed cost
in either case. The feasibility test uses closed balls throughout.
\end{proof}

\begin{lemma}[Exact recovery for a fixed law]\label{lem:fixed}
For every Borel probability $P$ on $\mathbb R^d$, $R(P)=0$ if and only if
distinct points of its support have distance strictly greater than two.
In this case a single Borel rule is exact on the product of the entire
signal ball and the support. Bounded support is then finite.
\end{lemma}
\begin{proof}
Suppose first that the infimum risk vanishes. By the restriction
swap bound, the restriction of $P$ to any open unit ball has zero
integrated squared distance between two independent draws. If the
restriction has positive mass, it is concentrated at a single point.
Two distinct support points at distance less than two would belong
to the open unit ball about their midpoint, contradicting this fact.

Every support point is now isolated and hence an atom, because the
support has full measure. Lemma~\ref{lem:pair} excludes equality at
distance two. Conversely, strict separation makes the observation
balls disjoint. The support is countable by separability, and finite
if bounded. Subtract the corresponding center on each closed ball,
using zero elsewhere. This is a Borel rule. The discrete
nonconfusability argument is classical \cite{shannon1956zero}. The
restriction step applies even when $P$ initially has no atoms.
\end{proof}

There is a useful geometric converse to the construction of
well-separated errors. Lim and McCann \cite[Theorem~1]{lim} use
enclosing spheres to describe the largest variance under a given
compact support constraint. We need a bound in terms of the
distance from just one point, which need not even belong to the support.

\begin{lemma}[Separation at one point]\label{lem:tangent}
Let \(Z\) have an admissible law with \(a>0\). Fix any \(c\) with \(\|c\|\le L\), and suppose \(Z=c\) or
\(\|Z-c\|\ge D\) almost surely. Then
\[
 D\le L+\frac aL.
\]
Equality forces the law, for some unit \(u\),
\[
 \frac{L}{D}\,\delta_{(L-D)u}
 +\frac{D-L}{D}\,\delta_{Lu}.
\]
If the separation is strict whenever \(Z\ne c\), both \(D<2L\)
and \(D<L+a/L\).
\end{lemma}
\begin{proof}
Let \(r=\|c\|\). Since \(a>0\), centering rules out a point mass
and gives \(D\le L+r\) by the triangle inequality, strictly for
strict separation. For \(D\le L\) the moment bound is immediate.
Otherwise \(r\in[D-L,L]\) is positive. Put \(v=c/r\) and
\(m=c-(D/2)v\). Then \(\|Z-m\|\ge D/2\) almost surely, even at
\(c\), and so
\[
 D^2/4\le \E\|Z-m\|^2=a+(r-D/2)^2\le a+(L-D/2)^2 .
\]
The first inequality is strict under strict separation. Equality
throughout forces \(r\in\{D-L,L\}\) and \(\|Z-m\|=D/2\) almost
surely. On this sphere the only point at distance at least \(D\)
from \(c\) is \(c-Dv\), by the parallelogram identity.
Taking \(u=v\) if \(r=L\) and \(u=-v\) otherwise gives the two
locations displayed above. Centering fixes their probabilities.
\end{proof}

If $1<L<2$ and $a=L(2-L)$, Lemma~\ref{lem:tangent} identifies
the only possible law with pair distances at least two, up to
rotation. It puts probabilities $L/2$ and $(2-L)/2$ on
$(L-2)u$ and $Lu$. The actual risk of this law is strictly
positive by Lemma~\ref{lem:pair}. In the opening example it is
$3/(4+2\sqrt3)$. The midpoint construction below approaches zero
risk while converging to exactly this law.

\begin{lemma}[A midpoint correction]\label{lem:midpoint}
Suppose $d\ge1$, $1<L$ and $0<a\le L^2$. For $a>L(2-L)$ a centered
error law with second moment $a$ and radius at most $L$ gives exact
recovery. For $a\le L(2-L)$ and every $\epsilon>0$ such a law gives
risk at most $\min\{a,L(2-L)-a\}+\epsilon$.
\end{lemma}
\begin{proof}
Fix a unit vector $u$. At $-su,Lu$, where $0<s\le L$, put masses
$L/D,s/D$ with $D=L+s$. This centers the law at second moment $Ls$,
the endpoint case of the bounded variance inequality
\cite{bhatia2000variance}. Taking $s=a/L$ always realizes the prescribed
moment. The rule $f(y)=y$ pays $a$. If $a>L(2-L)$ the two observation
balls are disjoint and exact recovery follows.

For the remaining upper bound suppose $L(2-L)/2\le a\le L(2-L)$.
Move mass $m/2$ from each endpoint to their common midpoint, where
\[
 m=4(Ls-a)/D^2 .
\]
The centroid stays fixed and the second moment decreases by
$mD^2/4=Ls-a$. Nonnegativity of the masses is equivalent to
$a\le Ls$ and $s(L-s)\le2a$. Write $\Delta=2-L$ and choose
\[
 s=\Delta+\min\{L-1,\Delta^2/(2L),\epsilon/(2L)\}.
\]
Then $D>2$, $s\le L$ and $Ls\ge a$. Moreover
$s(L-s)\le L\Delta+\Delta^2/2-\Delta^2\le2a$.

Return $y+su$ if it is feasible, and $y-Lu$ otherwise. Both endpoint
errors are decoded exactly. At the midpoint either answer has squared
loss $D^2/4$ for every signal. The resulting risk is exactly
$Ls-a\le L\Delta-a+\epsilon/2$ before any projection. This proves the
claim even at $a=L\Delta$.
\end{proof}

\section{Spreading the exceptional errors}\label{sec:angular}

When $a$ is small it can be cheaper to use many large offsets
of low probability. Two costs determine how many are useful.
For a fixed signal, we want at most one large offset to look
like the common small offset. This requires directions separated
on the scale $\sqrt\gamma$. Once a large offset is recognized,
all the directions in a cap of radius $\eta$ can be estimated to
squared error $O(\eta^2)$ with one answer. A cap accommodates
order $(\eta/\sqrt\gamma)^{d-1}$ separated directions when
$\sqrt\gamma\le\eta\le1$. Balancing the reciprocal count against
$\eta^2$ gives $\eta^2=\gamma^{(d-1)/(d+1)}$.

The following elementary geometric estimate records the constants
used below. For related cap estimates see Levenshtein's
tangent-plane comparison as given by Barg and Musin
\cite[\S3-A, Theorem~2]{bargMusinCaps}, the geodesic estimate of
Aubrun and Szarek \cite[\S5.1.2, (5.6)]{aubrunSzarekBanach},
and the volume argument in Vershynin
\cite[Lemma~4.2.6 and Proposition~4.2.10]{vershyninHDP}.
We prove the estimate directly in chord distance using concentric
radial layers.

\begin{lemma}[Packing and covering a cap]\label{lem:cap-packing}
Let $d\ge2$, $\|v\|=1$, $r\ge0$ and $t>0$. The cap of unit
vectors at Euclidean distance at most $r$ from $v$ has a $t$-net
in the cap with pairwise distances strictly greater than $t$.
Its size $n$ satisfies
\[
 n\le5^d(1+r/t)^{d-1},\qquad
 n\ge\frac{(r/t)^{d-1}}{2\cdot6^d}\quad\text{if }r\le1.
\]
\end{lemma}
\begin{proof}
Take a largest separated family, which is a net by maximality.
To count it, set $k=1+\lfloor r/t\rfloor$ and replicate the
directions at $k$ radii $1,1+t,\ldots,1+(k-1)t$.
Within a layer distances only increase. Between layers the
difference of the radii gives separation at least $t$.
Thus $nk$ disjoint open balls of radius $t/2$ fit inside the
ball of radius $2r+t/2$ about $v$, giving
$nk\le(1+4r/t)^d\le(5k)^d$.

For $0<t\le r\le1$ use a second set of $k$ radii, starting at
$1-r/2$ with spacing $t$. Every point of the ball of radius $r/2$
about $v$ has direction in the cap and length between $1-r/2$
and $1+r/2$. Rounding its length down to a layer and its direction
to a net point moves it by at most $t+(1+r/2)t<3t$. Comparing
volumes now gives $nk\ge(r/(6t))^d$. Use $k\le2r/t$.
When $r<t$, the lower bound follows already from $n\ge1$.
\end{proof}

\begin{lemma}[One offset and a cap of directions]\label{lem:angular}
Let $d\ge2$, $1<L<2$, $a>0$, $\gamma=L(2-L)-a>0$ and
$D=\gamma^{(d-1)/(d+1)}$. If $aD\le\gamma$, there is a centered
finite law supported in the ball of radius $L$, of total variance $a$
and risk at most
\[
 \bigl(1+8\cdot6^d\cdot10^{d-1}\bigr)aD .
\]
\end{lemma}
\begin{proof}
Put $\eta=\sqrt D/2$. Choose a unit vector $p$ and, in the chordal
cap of radius $\eta$ about $p$, unit vectors $u_1,\ldots,u_n$
at pairwise distances greater than $5\sqrt\gamma$. By
Lemma~\ref{lem:cap-packing} we may take
\[
 n\ge\frac1{2\cdot6^d}\left(\frac{\sqrt D}{10\sqrt\gamma}\right)^{d-1}
   =\frac1{2\cdot6^d\cdot10^{d-1}D}.
\]
Write $w=n^{-1}\sum_i u_i$ and $m=\|w\|$. Since
$\|u_i-u_j\|\le\sqrt D$, each $\langle u_i,w\rangle\ge1-D/2$,
whence $1/2\le m\le1$.

Use the atom $-rw$ with probability $1-\beta$ and otherwise choose
uniformly among $Lu_1,\ldots,Lu_n$. Set $\beta=r/(L+r)$, which
centers the law. To get the required variance choose $r\in(0,2L)$
satisfying
\[
 Lr(L+rm^2)=a(L+r).
\]
At zero the left side is smaller, and at $2L$ it is larger since
$m\ge1/2$ and $a<L^2$. Equivalently,
$(1-\beta)r^2m^2+\beta L^2=a$. This gives $rm\le L$ and
$\beta\le a/L^2\le a$. Also $r\ge a/L$ because $m\le1$.

At an observation $y$ return $y+rw$ if $\|y+rw\|\le1$, and
$y-Lp$ otherwise. This recovers the signal exactly on the first atom.
On the remaining atoms the first decision can occur only if
$\|x+d_i\|\le1$ with $d_i=Lu_i+rw$. Projecting onto $u_i$ gives
\[
 \|d_i\|\ge L+r(1-D/2)
 \ge L+\frac aL(1-D/2)
 =2-\frac{\gamma+aD/2}{L}
 \ge2-\frac32\gamma.
\]
When the first decision occurs the parallelogram identity gives
$\|2x+d_i\|^2\le4-\|d_i\|^2\le6\gamma$.
Two such indices would satisfy
$L\|u_i-u_j\|\le2\sqrt{6\gamma}<5\sqrt\gamma$,
contradicting separation.
The single possible wrong decision has squared loss at most four
because both its estimate and the signal are in the unit ball.
Every second decision has squared loss $L^2\|u_i-p\|^2\le D$.
Thus the worst risk is bounded by $\beta(D+4/n)$, proving the claim.
\end{proof}

\section{Why an arbitrary law must pay}\label{sec:lower}

We first find a part of the error distribution that is both large and
exactly centered after translation. Errors farther away are tested in
groups of nearby directions. A bound for each group is insufficient if
there are too many such groups. The interchange estimate controls this
number indirectly, since paying little risk forces concentration on
small pieces of the error ball.

\begin{lemma}[Center of a heavy restriction]\label{lem:center}
For $L\le2$ there is $m_d>0$ depending only on $d$ such that any
admissible law admits $c\in LK$ with
\[
 P\{\|Z-c\|\le1/2\}\ge m_d,\qquad
 \int_{\|z-c\|\le1/2}(z-c)\,dP(z)=0.
\]
\end{lemma}
\begin{proof}
Maximize the continuous function
$\Psi(y)=\E(1/4-\|Z-y\|^2)_+$ on $2K$.
If $N$ balls of radius $1/4$ with centers in $2K$ cover $2K$,
their centers give a sum of values at least $3/16$. Hence at a
maximizer $c$ the closed half-unit ball $A_0$ about $c$ has
mass at least $3/(4N)$. Let $c'$ be the mean of this restriction.
It belongs to $LK$, and
\[
 \Psi(c')\ge\int_{A_0}(1/4-\|z-c'\|^2)\,dP(z)
          =\Psi(c)+P(A_0)\|c-c'\|^2 .
\]
Thus $c=c'$. This is the quadratic comparison in Epanechnikov
mean shift \cite[proof of Theorem~1]{comaniciu}
\cite[Lemma~4]{huang}. It works for a singular law since mass on
the sphere contributes zero at the old center and enters the signed
quadratic at the new one.
\end{proof}

Let $Q$ be the law of $Z-c$. Given a projected rule for $P$ with
risk at most $R$, adding $c$ to its input gives a rule $q$ with the
same bound for $Q$. With $r=\|c\|$ and $A=\{w:\|w\|\le1/2\}$ we have
\begin{align}
 \int z\,dQ(z)&=-c, &
 \int\|z\|^2\,dQ(z)&=a+r^2, &
 \int_A z\,dQ(z)&=0 .\label{eq:translated}
\end{align}
For $0<s\le1/8$, define a shell and its portion in a cap by
\[
 B_s=\{z:1/2<\|z\|\le2-s\},\quad
 B_s(u)=\{z\in B_s:\|z/\|z\|-u\|\le\sqrt{s}/2\},\quad \|u\|=1.
\]
We call $B_s(u)$ a packet. One admissible signal tests the entire
packet. Conditioning makes it possible to use the same observation
with a central error and a displaced signal, in the spirit of
constrained risk comparisons \cite[Corollary~2]{duchi}.

\begin{lemma}[A common test for a packet]\label{lem:packet}
Let $Q$ be the law of $Z-c$ for the center of Lemma~\ref{lem:center}.
Write $A=\{w:\|w\|\le1/2\}$, $Q(A)\ge m>0$, and let $R$ bound
the uniform risk of a projected rule $q$ for this translated law.
For $2048R/m\le s\le1/8$ with $s>0$ and any unit direction $u$,
\[
 \int_{B_s(u)} \|z\|^2\,dQ(z)\le6R.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:swap}, $\int_A\|w\|^2\,dQ(w)\le2R$.
The elementary geometry of the packet gives a signal $x$ with
$\|x\|\le1-s/16$ and $\|x+z\|\le1$ throughout $B_s(u)$.
In fact take $x=-(1-s/4)u$. Writing $z=\rho v$ and $b=1-s/4$ gives
\[
 \|x+z\|^2=(\rho-b)^2+\rho b\|v-u\|^2
 \le (1-3s/4)^2+s/2\le(1-s/32)^2 ,
\]
since $1/2<\rho\le2-s$ and $\|v-u\|\le\sqrt s/2$.
For $D=\{w\in A:\|x+w\|\le1\}$, centering on $A$ gives
\[
 Q(D)\ge\int_A (1-\|x+w\|^2)\,dQ(w)
 \ge ms/16-2R.
\]
Thus $Q(D)>0$ and $Q(D)\ge72R$.

For fixed $z\in B_s(u)$ the observation $x+w+z$ arises both at
signal $x+w$ and error $z$, and at signal $x+z$ and error $w$.
Write $F(z,w)$ and $G(z,w)$ for their respective squared losses.
The triangle inequality gives $\|z\|^2\le3(F+G+\|w\|^2)$.
Integration over $w\in D$ bounds the contributions of $G$ and
$\|w\|^2$ together by $9R$ after multiplication by three.
This is at most $Q(D)\|z\|^2/2$ since $\|z\|>1/2$. Consequently
\[
 Q(D)\|z\|^2\le6\int_D F(z,w)\,dQ(w).
\]
Integrate over $z\in B_s(u)$, interchange the integrals, and bound
the inner integral by $R$ at signal $x+w$. The resulting factor
$Q(D)$ cancels, as claimed.
\end{proof}

\begin{lemma}[From angular packets to a whole shell]\label{lem:shell}
Fix $d\ge1$ and put $p=(d-1)/(d+1)$. Let $P$ be any probability
law on $\mathbb R^d$ with finite second moment. Suppose a Borel
rule $q$ taking values in the unit ball satisfies
\[
 \sup_{\|x\|\le1}\int \|q(x+z)-x\|^2\,dP(z)\le R.
\]
For $0<s\le1/8$, if $\int_{B_s(u)}\|z\|^2\,dP(z)\le R$ for every unit vector $u$,
then $s^pP(B_s)\le C_dR$ for a constant depending only on $d$.
\end{lemma}
\begin{proof}
Write $D=s^p$. In dimension one the two directions cover $B_s$,
and $D=1$, so the assertion follows from $\|z\|^2\ge1/4$ there.
For $d\ge2$ cover the ball of radius two by $N_d$ balls of
radius $1/4$. Consider one intersection $S$ of positive mass
with $B_s$.
Lemma~\ref{lem:swap} bounds the integrated squared distance by $4RP(S)$.
Thus some $w\in S$ satisfies
$\int_S\|z-w\|^2\,dP(z)\le4R$.

On $\|z-w\|>\sqrt D$ we have
$D\|z\|^2\le4\|z-w\|^2$, costing at most $16R$.
The other directions $z/\|z\|$ are within $4\sqrt D$ of
$w/\|w\|$, since normalization on $B_s$ is $4$-Lipschitz
by the triangle inequality.

Take $r=4\sqrt D$ and $t=\sqrt s/2$ in Lemma~\ref{lem:cap-packing}.
The identity $D(\sqrt D/\sqrt s)^{d-1}=1$ bounds the number
of packets by $5^d9^{d-1}/D$. Summing their energy bounds
and adding the cost outside the cap gives
\[
 D\int_S\|z\|^2\,dP(z)\le (16+5^d9^{d-1})R.
\]
Sum over the $N_d$ balls and use $\|z\|^2\ge1/4$ on $B_s$.
\end{proof}

\begin{lemma}[Integrating the shell bound]\label{lem:layer}
Let $P$ be a probability law, $d\ge1$, $p=(d-1)/(d+1)$ and
$B,R\ge0$. Suppose $s^pP(B_s)\le R$ whenever $B\le s$ and
$0<s\le1/8$. Then
\[
 \int_{\|z\|>1/2}(2-\|z\|)_+\,dP(z)
 \le K_d(B+R)
\]
for a constant depending only on $d$.
\end{lemma}
\begin{proof}
Apply the layer cake formula on $\{\|z\|>1/2\}$ to
$f(z)=(2-\|z\|)_+/16$. Its values lie in $[0,1/8]$, and
$f(z)\ge s>0$ implies $\|z\|\le2-16s\le2-s$. Thus
\[
 \int_{\|z\|>1/2} f(z)\,dP(z)
 \le \int_0^{1/8} P(B_s)\,ds
 \le B+R\int_0^{1/8}s^{-p}\,ds .
\]
The last integral is finite since $p<1$.
\end{proof}

\begin{lemma}[The opposite location]\label{lem:defect}
Let $r=\|c\|$, let $u=c/r$ when $r>0$ and $u=0$ otherwise,
and set $D_*=\int_{A^c}(2-\|z\|)_+\,dQ(z)$. Then
\[
 \int_{A^c}\|z+2u\|^2\,dQ(z)\le2(a+r^2)-4r+4D_*.
\]
\end{lemma}
\begin{proof}
The scalar bound $4\le t^2+4(2-t)_+$ for $t\ge0$ implies
$\|z+2u\|^2\le2\|z\|^2+4\langle u,z\rangle+4(2-\|z\|)_+$.
The second moment of $Q$ equals $a+r^2$, while its first moment
on $A^c$ is $-c$ by local centering. Integrating proves the claim.
\end{proof}

\begin{lemma}[Choosing the lower rate]\label{lem:rate-algebra}
Let $H>0$, $1<L<2$, $a>0$, $\gamma=L(2-L)-a>0$ and
$p=(d-1)/(d+1)$ with $d\ge1$. Suppose $0\le r\le L$, $R\ge0$,
\[
 2r\le a+r^2+HR,\qquad a\le2R+16w,
\]
and $s^pw\le HR$ whenever $0<s\le1/8$, $HR\le s$ and $L+r\le2-s$.
Then $\min\{a\gamma^p,\gamma\}\le(2+128H)R$.
\end{lemma}
\begin{proof}
If $\gamma\le8HR$, the second term suffices. Otherwise
\[
 (2-L-r)(L-r)=\gamma+a+r^2-2r\ge\gamma-HR>7\gamma/8 .
\]
Since $0\le L-r\le2$, we have $L+r\le2-\gamma/8$.
Also $\gamma\le1$, so the hypothesis at $s=\gamma/8$
gives $\gamma^p w\le8^p HR\le8HR$.
Multiplying the second inequality by $\gamma^p\le1$ yields the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
Take a projected rule with worst risk at most $R$. In the translated
coordinates \eqref{eq:translated} put $w=Q(A^c)$.
Apply Lemma~\ref{lem:shell} to $Q$ using $6R$ for both bounds.
Lemma~\ref{lem:packet} supplies the directional bound for
$s\ge 2048R/m_d$. By Lemma~\ref{lem:layer} there is a single
dimension constant $H>0$ large enough that
\[
 2D_*\le HR,\qquad s^p Q(B_s)\le HR\quad(HR\le s\le1/8,\ s>0).
\]
By \eqref{eq:translated}, Lemma~\ref{lem:swap} and
$\|Z-c\|\le L+r\le4$ we have $a\le2R+16w$.
Lemma~\ref{lem:defect} gives $2r\le a+r^2+HR$.
If $L+r\le2-s$ then $Q(B_s)=w$. Thus
Lemma~\ref{lem:rate-algebra} yields the lower bound in
\eqref{eq:rate}, first for each rule, then for the two infima.

By Lemma~\ref{lem:midpoint}, $\risk_d(L,a)\le\min\{a,\gamma\}$.
This proves the upper bound in dimension one and whenever
$\gamma\le a\gamma^p$. In the remaining case use
Lemma~\ref{lem:angular}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
For $L\le1$, Lemma~\ref{lem:swap} with $S=K$ gives $R(P)\ge a/2$,
and the identity rule costs $a$. For $L>1$ the two locations of
Lemma~\ref{lem:midpoint} permit exact recovery above the threshold.
Below the threshold Theorem~\ref{thm:rates} gives a positive infimum.
At equality the midpoint construction gives infimum zero, while
Lemmas~\ref{lem:fixed} and~\ref{lem:tangent} exclude zero risk
for every individual law.
\end{proof}

\section{How many offsets are needed?}\label{sec:finite}

The preceding constructions all have finite support. Their costs
in support size differ. The midpoint construction requires just
one additional error location, whereas a smaller angular cost
can require a growing alphabet. We first quantify this distinction.
The binary case has a separate transition at $a=1/4$.

Support size also arises in the design of artificial noise.
For a fixed detector with $M$ simple hypotheses, bounded noise values
and continuous conditional risks, Bayram, Gezici and Poor
\cite[Theorem~4]{bayram2010noise} obtain an optimizer on at most
$M$ points by convex geometry. Uhlich \cite{uhlich2015bayes}
studies reductions in Bayes risk by averaging a given estimator over
added noise. Here we optimize the rule and the law jointly over a
continuum of possible signals and quantify the cost of each budget.

\begin{lemma}[One packet per atom]\label{lem:finite-lower}
Let $d\ge1$, $1<L<2$, $a>0$ and $\gamma=L(2-L)-a>0$.
If an admissible error law $P$ is carried by at most $N\ge1$ points,
then $R(P)\ge c_d\min\{a/N,\gamma\}$.
\end{lemma}
\begin{proof}
Use the same center and translations as in the unrestricted lower
bound. Translation preserves the support budget and the risk.
For any projected rule of worst risk at most $R$, either
$\gamma\le C_d R$ or, writing $Q$ for the translated law and
$s=\gamma/8$,
\[
 a\le 2R+\int_{B_s}\|z\|^2\,dQ(z),
 \qquad
 \sup_{\|u\|=1}\int_{B_s(u)}\|z\|^2\,dQ(z)\le6R .
\]
In the second case cover the support inside $B_s$ by centering one
packet on the direction of each atom there. Summing the energy
estimates gives $a\le(2+6N)R\le8NR$. Either alternative suffices.
Taking the infimum over rules proves the claim.
\end{proof}

\begin{lemma}[Support of the midpoint construction]\label{lem:finite-midpoint}
For $d\ge1$, $L>1$ and $0<a\le L^2$ the exact recovery construction
in Lemma~\ref{lem:midpoint} uses two atoms when $a>L(2-L)$.
The approximation for $a\le L(2-L)$ uses at most three.
\end{lemma}
\begin{proof}
The first construction uses only the two endpoints. The second
adds at most their midpoint. In the range where the identity rule
suffices one can again use just the two endpoints.
\end{proof}

\begin{lemma}[Two possible errors]\label{lem:two-atoms}
Suppose $d\ge1$, $L>1$ and $0<a\le L(2-L)$.
Every admissible law on at most two points has risk at least $a/2$,
and one such law has risk at most $a$.
\end{lemma}
\begin{proof}
The endpoints in Lemma~\ref{lem:midpoint} and the identity rule
give the upper bound. A centered law of positive second moment
supported on at most two points has exactly two distinct atoms
$u,v$. Write $b=\|u\|$ and $D=\|u-v\|$. If $D>2$, then
$2-L<b\le L$. With $Z$ distributed according to this law,
\[
 Db=D\|\mathbb E(u-Z)\|\le D\mathbb E\|u-Z\|
 =\mathbb E\|u-Z\|^2=b^2+a .
\]
This gives $a>b(2-b)\ge L(2-L)$, a contradiction.
Thus both atoms are in a closed unit ball about their midpoint.
The restriction swap bound gives $R(P)\ge a/2$.
\end{proof}

\begin{lemma}[Truncating the angular construction]\label{lem:finite-angular}
Under the assumptions of Lemma~\ref{lem:angular}, for every $N\ge3$
there is an admissible law on at most $N$ points whose risk is bounded by
\[
 \bigl(1+8\cdot6^d\cdot10^{d-1}\bigr)a\max\{D,1/N\}.
\]
\end{lemma}
\begin{proof}
From the $n$ directions in the proof of Lemma~\ref{lem:angular} keep
$k=\min\{n,N-1\}$. Recompute their mean, the offset and the weights
using just these $k$ directions. All projection and separation estimates
still apply. The resulting law has at most $k+1$ atoms, and its risk
is bounded by $a(D+4/k)$. For $k=n$ use the original bound on $4/n$.
For $k=N-1$ use $4/k\le8/N$.
\end{proof}

\begin{theorem}[A bound on the number of possible errors]\label{thm:finite}
Let $d\ge1$, $L>1$, $0<a\le L^2$ and $\gamma=L(2-L)-a$.
If $\gamma<0$, then $\mathcal R_{d,N}(L,a)=0$ for $N\ge2$.
If $\gamma\ge0$, then
\[
 \frac a2\le\mathcal R_{d,2}(L,a)\le a
\]
and, uniformly over integers $N\ge3$,
\[
 \mathcal R_{d,N}(L,a)\asymp_d
 \min\bigl\{\gamma,\ a\max\{D,1/N\}\bigr\},
 \qquad D=\gamma^{(d-1)/(d+1)} .
\]
Take $D=1$ for $d=1$, including at $\gamma=0$.
At the threshold the last display means that the infimum is zero.
\end{theorem}
\begin{proof}
The negative-gap case and the two-point estimate follow from
Lemmas~\ref{lem:finite-midpoint} and~\ref{lem:two-atoms}.
For $N\ge3$ and $\gamma\ge0$ the midpoint construction gives
$\mathcal R_{d,N}(L,a)\le\min\{a,\gamma\}$, which settles the
upper bound in dimension one and whenever $\gamma\le a\max\{D,1/N\}$.
Otherwise $\gamma>0$ and $aD<\gamma$, so
Lemma~\ref{lem:finite-angular} supplies the asserted upper bound.
For $\gamma>0$ the unrestricted lower bound still applies.
Combine it with Lemma~\ref{lem:finite-lower} and use
\[
 \max\{\min\{aD,\gamma\},\min\{a/N,\gamma\}\}
   =\min\{a\max\{D,1/N\},\gamma\}.
\]
\end{proof}

In particular, if $0<\gamma\le aD$ then three atoms already achieve the
unrestricted order. Suppose instead that $aD/\gamma\to0$ with $d$
fixed and $\gamma>0$. In this regime a support budget $N\ge3$ keeps
the restricted risk within a constant factor of the unrestricted risk
precisely when $ND$ stays bounded away from zero. Indeed after division
by $aD$ the displayed rate becomes
$\min\{\gamma/(aD),\max\{1,1/(ND)\}\}$.

\subsection{The binary case}

Two-point priors also occur in classical bounded location problems
\cite{casella1981,berry1990,eichenauer1992,boratynska2005}, where the
question is when two points (or a spherical shell) of the parameter
space form a least favorable prior for a fixed error law. Here two
values specify the error law that the designer can choose. For the
lower bound, the possible signals form a chain.

\begin{lemma}[A chain of signals]\label{lem:chain}
Let $u,v$ be distinct atoms of any error law $P$, with probabilities
$p,q>0$ and separation $D=\|u-v\|$. For every positive integer $n$
with $nD\le2$,
\[
 npqD^2\le \bigl(n(p+q)+2\sqrt{pq}\bigr)R(P).
\]
\end{lemma}
\begin{proof}
For a rule $f$ with maximal risk at most $R$, consider the feasible
signals $x_j=(j-n/2)(u-v)$ for $0\le j\le n$. Write
\[
 A_j=\|f(x_j+u)-x_j\|,\qquad B_j=\|f(x_j+v)-x_j\|.
\]
Each of the $n$ edges has a common reading $x_j+u=x_{j+1}+v$.
Thus $D\le A_j+B_{j+1}$. Sum over the edges, group the two ends
together, and use Cauchy--Schwarz to obtain
\[
 nD^2\le (A_0+B_n)^2 + \sum_{j=1}^{n-1}(A_j+B_j)^2.
\]
At an interior signal the two errors draw on the same risk budget,
$pA_j^2+qB_j^2\le R$. Thus $pq(A_j+B_j)^2\le(p+q)R$.
At the ends we have $pq(A_0+B_n)^2\le(\sqrt p+\sqrt q)^2R$.
This proves the inequality after taking the infimum.
\end{proof}

\begin{theorem}[Exact two-error optimum]\label{lem:binary-inf}
Let $d\ge1$, $L>1$ and $0<a\le L(2-L)$. Among centered error laws of
radius at most $L$, second moment $a$, and at most two possible values,
the infimum of $R(P)$ is
\[
 \frac{a}{1+\min\{1,2\sqrt a\}}.
\]
It is attained if and only if $a>1/4$.
\end{theorem}
\begin{proof}
Use the notation of Lemma~\ref{lem:chain}. The moment assumption forces
two atoms. We have $p+q=1$, $pqD^2=a$ and $D\le2$ by
Lemma~\ref{lem:two-atoms} and its proof. Set $n=\lfloor2/D\rfloor$.
Then $(n+1)D>2$ and $n\ge1$, so $nD>1$. The chain bound gives
\[
 R(P)\ge\frac{a}{1+2\sqrt a/(nD)}
       >\frac{a}{1+2\sqrt a}.
\]
This rules out attainment of the smaller-moment formula, including
at $a=1/4$.

Conversely, suppose $a\le1/4$ and choose any $1<D\le L$. Take
opposite errors on a line, of radii
$(D\pm\sqrt{D^2-4a})/2$, with probabilities chosen to center them.
The product of the radii is $a$, and Lemma~\ref{lem:pair} gives risk
$aD/(D+2\sqrt a)$. Let $D$ decrease to one. At exactly one a chain
of three signals becomes feasible.

If $a>1/4$, take the symmetric pair of radius $\sqrt a$. Its
separation is greater than one and at most two, so
Lemma~\ref{lem:pair} gives $a/2$. This attains the lower bound in
Lemma~\ref{lem:two-atoms}.
\end{proof}

\section{The first-order cost at the threshold}\label{sec:sharp}

For $1<L<2$ fixed, we now know the order of the risk as
$\gamma\downarrow0$. To obtain the coefficient we must rule out
the possibility that spreading the two main offsets slightly saves
a fixed fraction of the midpoint cost. A comparison at a typical
offset would lose too much. Its fluctuations can be of order
$\sqrt\gamma$, larger than the quantity we are trying to measure.

We first show that every near-optimal law concentrates around a
tangent pair. We then control the aggregate shortfall in separation
between the two clusters, down to arbitrarily small scales. A signed
quadratic identity converts this estimate into a bound on the
portion of the missing energy carried by the clusters. Two priors
near opposite endpoints of the signal ball charge the remaining
energy directly to the risk.

\subsection{Finding the two clusters}

\begin{lemma}[Orientation at the boundary]\label{lem:orientation}
Fix $d\ge1$ and $0<\xi\le1/2$. There are $C,\delta>0$
depending only on these choices with the following property.
Suppose $1+\xi\le L\le2-\xi$, $0<\gamma=L(2-L)-a\le\delta$,
and an admissible law has a rule of uniform risk at most $R$,
where $0<R\le2\gamma$. Then there is a unit vector $e$ such that
\[
 \mathbb E\min\{\|Z+(2-L)e\|^2,\|Z-Le\|^2\}\le CR .
\]
\end{lemma}
\begin{proof}
Take the translated law $Q$ and center $c$ of Lemma~\ref{lem:packet},
put $r=\|c\|$, $\Delta=2-L$, $w=Q(A^c)$, and use the deficit
$D_*$ of Lemma~\ref{lem:defect}. Fix $H=H_d>0$ such that $2D_*\le HR$
by the shell and layer estimates. Since $\|Z-c\|\le L+r\le4$,
\[
 (\Delta-r)w\le D_* ,\qquad a\le2R+16w,\qquad
 (r-\Delta)(L-r)\le HR-\gamma .
\]
The last inequality follows from Lemma~\ref{lem:defect}.
Write $J=32H/\xi$ and take $\delta=\min(\xi/16,\xi/(4J))$.
Then $a=L\Delta-\gamma\ge\xi-\delta$, so $w\ge\xi/32$.
It follows that $\Delta-r\le JR\le \xi/2$ and in particular $r>0$.

If $r\le1$, take $b=\Delta$. Then $L-r\ge\xi$ gives
$r-\Delta\le HR/\xi$. If $r\ge1$, take $b=L$ instead,
using $r-\Delta\ge\xi$ to get $L-r\le HR/\xi$.
In either case $|r-b|\le JR\le1$. Set $u=c/r$.
The two points $bu,(b-2)u$ are the desired tangent pair for
$e=-u$ in the first case and $e=u$ in the second.
For $z=Z-c$ in $A$ compare $Z$ to $bu$ and otherwise to
$(b-2)u$. By $\|x+y\|^2\le2\|x\|^2+2\|y\|^2$,
the expected squared distance to the nearer point is at most
\[
 2\int_A\|z\|^2\,dQ(z)
 +2\int_{A^c}\|z+2u\|^2\,dQ(z)+2(r-b)^2 .
\]
The first integral is at most $2R$. The second is bounded by
$2(\Delta-r)(L-r)-2\gamma+4D_*\le(4J+2H)R$
by Lemma~\ref{lem:defect}. Taking $C=4+12J+4H$ suffices.
\end{proof}

For a unit vector $e$, abbreviate $a_0=(L-2)e$ and $b_0=Le$.
If the expected squared distance to this pair is at most $T$, then
the closed $\epsilon$-balls $A,B$ about $a_0,b_0$, with
$0<\epsilon\le1/32$, satisfy
\begin{align}
 q_0&=P((A\cup B)^c)\le T/\epsilon^2,\nonumber\\
 \max\left\{\left|P(A)-\frac L2\right|,
 \left|P(B)-\frac{2-L}2\right|\right\}&\le\epsilon+4q_0.\label{eq:masses}
\end{align}
Indeed Markov's inequality gives the first bound. Approximate
$\langle Z,e\rangle$ by $L-2\ind_A(Z)$ or by
$L-2+2\ind_B(Z)$. Each approximation has error at most $\epsilon$
on the two balls and at most four elsewhere. Use $\E Z=0$.
Also the two unnormalized squared deviations within the respective
balls sum to at most $T$.

\subsection{A bound for pairs at all scales}

A pair $x,y$ of possible errors gives a common reading precisely
when some closed unit ball contains both. We organize the centers
of these balls along lines in the direction $e$.

\begin{lemma}[Centers on one line]\label{lem:compact-line}
Let \(P\) be a probability law on \(\mathbb R^d\) and let \(R\)
bound its known-law minimax risk from above. Suppose \(A,B\)
are Borel sets with
\(\langle y-x,e\rangle\ge1\) for all \(x\in A,y\in B\),
where \(\|e\|=1\). For any \(w\in\mathbb R^d\) the pairs
\((x,y)\in A\times B\) satisfying
\[
   \|x-w-te\|\le1,\qquad\|y-w-te\|\le1
   \qquad\text{for some }t\in\mathbb R
\]
lie in a measurable set of \(P\otimes P\) mass at most \(16R\).
In particular one can take the closed balls of radius
\(\epsilon\le1/32\) about \((L-2)e\) and \(Le\), respectively.
\end{lemma}

\begin{proof}
Write \(A_t=A\cap(w+te+K)\) and \(B_t=B\cap(w+te+K)\),
with masses \(a_t,b_t\). Lemma~\ref{lem:swap} on \(A_t\cup B_t\)
bounds the integral of squared pair distance by \(4R(a_t+b_t)\).
Its part on \(A_t\times B_t\) alone is at least \(a_tb_t\).
Hence \(\min(a_t,b_t)\le8R\).

Keep just the parameters \(t\) for which both pieces are nonempty.
At each such \(t\), choosing \(y\in B_t\) shows that for every
\(x\in A\),
\[
  \langle x-w-te,e\rangle
   \le \langle y-w-te,e\rangle-1\le0.
\]
Likewise \(\langle y-w-te,e\rangle\ge0\) for every \(y\in B\).
Thus among the retained parameters \(A_t\) decreases and \(B_t\)
increases as \(t\) increases. Let \(U\) be the union of the retained
\(A_t\) with \(a_t\le8R\), and \(V\) the corresponding union on
the \(B\) side. Each union is measurable of mass at most \(8R\).
Indeed an increasing family indexed by a subset of the real line
has a countable cofinal subfamily, including the largest index if
there is one. Continuity from below applies, and reversing the order
handles a decreasing family. This covers atoms at the endpoints, just as in the super-uniform
bound for a distribution function evaluated at its own draw
\cite[Theorem~21]{shaw2018inference}.
Every pair in question lies in
\((U\times\mathbb R^d)\cup(\mathbb R^d\times V)\), as required.
\end{proof}

\begin{lemma}[Parallel lines through pairs]\label{lem:transverse-grid}
Fix $d\ge1$, a unit vector $e$, $m\in\mathbb R^d$ and $0<s\le1$.
Put $D=s^{(d-1)/(d+1)}$. There is a set $W\subset e^\perp$ of
cardinality at most $100^d/D$ with the following property.
If $M=(x+y)/2$ satisfies $\|M-m\|\le\sqrt D$, and
\[
 \langle e,y-x\rangle\ge1,\qquad \|y-x\|\le2-s ,
\]
a closed unit ball containing $x$ and $y$ has its center
on $w+\mathbb R e$ for some $w\in W$.
\end{lemma}
\begin{proof}
Write $P$ for projection onto $e^\perp$. We first cover the ball of
radius $\sqrt D$ about $Pm$ in that subspace with mesh $\sqrt s/8$.
In dimension one take $W=\{0\}$. Otherwise lift each $z\in e^\perp$,
$\|z\|\le\sqrt D$, to the unit vector
\[
 v=z/2+\sqrt{1-\|z\|^2/4}\,e.
\]
Then $\|v-e\|\le\|z\|$. Take a $\sqrt s/16$-net of this cap of
radius $\sqrt D$ as in Lemma~\ref{lem:cap-packing}, and let $W$ be
the image of its points $u$ under $u\mapsto Pm+2Pu$.
Projection contracts distances, so this gives the required mesh.
Since $t=\sqrt{D/s}\ge1$ and $t^{d-1}D=1$, the number of
points is at most $5^d(1+16t)^{d-1}\le100^d/D$.

Choose $w\in W$ with $\|b\|\le\sqrt s/8$ for $b=w-PM$.
With $z=y-x$, set
\[
 h=b-\frac{\langle b,z\rangle}{\langle e,z\rangle}e .
\]
Then $P(M+h)=w$, $h\perp z$ and $\|h\|\le3\|b\|$.
Consequently the squared distances of $x,y$ from $M+h$ are both
$\|z\|^2/4+\|h\|^2\le(1-s/2)^2+9s/64\le1$.
\end{proof}

\begin{lemma}[Joint shell estimate]\label{lem:joint-shell}
Fix $d\ge1$, $1<L<2$, a unit vector $e$ and
$0<\epsilon\le1/32$. Write $a_0=(L-2)e$, $b_0=Le$ and let
$A,B$ be the closed $\epsilon$-balls about $a_0,b_0$ respectively.
Suppose $P$ is an admissible error law and $R>0$ bounds the worst
risk of a rule taking values in the unit ball. Assume also
\[
 \int_A\|x-a_0\|^2\,dP(x)\le R,\qquad
 \int_B\|y-b_0\|^2\,dP(y)\le R.
\]
With $\mu=(P|_A)\otimes(P|_B)$ the product of the unnormalized
restrictions and $p=(d-1)/(d+1)$,
\[
 \mu\{(x,y):\|y-x\|\le2-s\}\le C_d R s^{-p}
 \quad (0<s\le1).
\]
Consequently
\[
 \int (4-\|y-x\|^2)_+\,d\mu(x,y)
 \le C'_d R\epsilon^{2/(d+1)} .
\]
\end{lemma}
\begin{proof}
For $(x,y)\in A\times B$,
$\|y-x\|\ge\langle e,y-x\rangle\ge2-2\epsilon\ge1$.
Fix $0<s\le1$ and put $D=s^p$. Pairs where
$\|x-a_0\|>\sqrt D$ or $\|y-b_0\|>\sqrt D$ have total
$\mu$-mass at most $2R/D$, by the two moment inequalities.
Otherwise $(x+y)/2$ is within $\sqrt D$ of $(a_0+b_0)/2$.
Apply Lemma~\ref{lem:transverse-grid} with that reference midpoint.
If $\|y-x\|\le2-s$, a closed unit ball containing both points
has its center on one of at most $100^d/D$ lines. Along each
line Lemma~\ref{lem:compact-line} gives a measurable cover of
$P\otimes P$ mass at most $16R$. A union bound proves the first
claim with $C_d=2+16\cdot100^d$.

For the second claim put $f=(4-\|y-x\|^2)_+/4$.
On $A\times B$ we have
$f\le(2-\|y-x\|)_+\le2\epsilon$, and $f\ge s>0$ implies
$\|y-x\|\le2-s$. Applying the layer cake formula at all scales gives
\[
 4\int f\,d\mu
 \le4C_d R\int_0^{2\epsilon}s^{-p}\,ds
 =\frac{4C_d R}{1-p}(2\epsilon)^{1-p}.
\]
Here $1-p=2/(d+1)$.
\end{proof}

\subsection{Accounting for the missing energy}

The next identity is the reason to keep the moment defect signed.
For any unit $u$, put
\[
 D_u(z)=1-\|z-(L-1)u\|^2.
\]
By centering, $\E D_u(Z)=1-a-(L-1)^2=\gamma$.
If two clusters are almost separated, the part of this expectation
coming from the clusters should be small. But a displacement inside
the unit sphere about $(L-1)u$ may have a large positive contribution.
Aligning $u$ with the mean of one cluster lets negative contributions
from the other cluster cancel it.

\begin{lemma}[Keeping the signed defect]\label{lem:signed}
Let \(0<\xi\le 1/2\), \(1+\xi\le L\le2-\xi\), and let
\(P\) be an admissible law. Set \(\delta=(\xi/8)^2\).
Suppose disjoint Borel sets \(A,B\) have masses \(\alpha,\beta\) with
\[
 \left|\alpha-\frac L2\right|\le\delta,\qquad
 \left|\beta-\frac{2-L}2\right|\le\delta,
 \qquad \int_A\|z-(L-2)e\|^2\,P(dz)\le T\le\delta
\]
for a unit \(e\). There exists a unit \(u\) with
\(\|u-e\|^2\le 64T/\xi^2\) such that
\[
 2\beta\int_{A\cup B}\bigl(1-\|z-(L-1)u\|^2\bigr)\,P(dz)
 \le \int_{A\times B}(4-\|y-x\|^2)_+\,P(dx)P(dy).
\]
\end{lemma}
\begin{proof}
Write \(M=-\int_A z\,P(dz)\), \(t=\alpha(2-L)\), and
\(r=\|M\|\). Cauchy--Schwarz gives
\(\|M-te\|^2\le\alpha T\le T\).
Since \(\alpha\ge1/4\) and \(t\ge\xi/4\), we have
\(r\ge t-\xi/8>0\). Set \(u=M/r\). Then
\(t\|u-e\|\le |t-r|+\|M-te\|\le2\sqrt T\).
Also \(\beta\ge\xi/4\) and
\[
 G=\alpha L-2\beta+r
 \ \ge\ 2(\alpha-\beta)-\xi/8 \ \ge\ 0.
\]
Denote the signed integral on the left before its factor \(2\beta\)
by \(I\), and put
\[
 X=\int_A\|z-(L-2)u\|^2\,P(dz),\quad
 Y=\int_B\|z-Lu\|^2\,P(dz),\quad
 K=\int_B(L-\langle z,u\rangle)\,P(dz).
\]
The radius bound gives \(0\le Y\le2LK\). Expanding the squares and
using \(\int_A z\,P(dz)=-ru\) gives
\[
 \int_{A\times B}(4-\|y-x\|^2)\,P(dx)P(dy)-2\beta I
 =\beta X+(2\beta-\alpha)Y+2GK.
\]
If \(2\beta\ge\alpha\) all three terms are nonnegative. Otherwise
the last two sum to at least \(2[2\beta(L-1)+r]K\), again nonnegative.
Taking the positive part on the pair side proves the inequality.
\end{proof}

\begin{lemma}[Two endpoint priors]\label{lem:forecast}
Suppose a rule taking values in the closed unit ball has maximal risk
at most $R>0$. Write $r=\sqrt R$. Let $m$ be a point, let $u$ be a unit
vector and assume that each closed ball of radius $Cr$ about $m-u$
and $m+u$ has error probability at least $c$, where $c,C>0$. Put
$K=4/c+4+8C$. If $Kr\le1$, then
\[
 P\{z:1-\|z-m\|^2\ge Kr\}\le(1+Kr)R.
\]
\end{lemma}
\begin{proof}
Call the event on the left $S$. On $S$ we have $\|z-m\|\le1-Cr$.
Take $b=m-u$, $A=\{w:\|w-b\|\le Cr\}$ and $t=Cr u-m$.
For $w\in A$ and $z\in S$, both $t+w$ and $t+z$ are feasible signals.
The two ways of forming the observation $t+w+z$ give error lengths
\[
 X=\|f(t+w+z)-(t+w)\|,\qquad
 Y=\|f(t+w+z)-(t+z)\|.
\]
With $D=\|z-b\|$, we have $D-X\le Y+Cr$ and $D+X\le4$. Thus
\[
 D^2\le X^2+4Y+4Cr
 \le X^2+\frac2rY^2+(2+4C)r .
\]
Integrate over $w\in A$ with the conditional law, then over $z\in S$
without renormalizing. For each $w$, the integral of $X^2$ over $S$
is at most $R$. For each $z$, the conditional integral of $Y^2$ over
$A$ is at most $R/c$. Consequently
\[
 \int_S\|z-b\|^2\,dP(z)\le R+\tfrac12 Kr\,P(S).
\]
Replace $u$ by $-u$ and average the two comparisons. The two squared
distances have mean $1+\|z-m\|^2$. Hence
$(1-Kr/2)P(S)\le R$, and $(1-Kr/2)(1+Kr)\ge1$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
The upper bound on risk follows from Lemma~\ref{lem:midpoint}.
Take a projected rule with worst risk $R\le\gamma$ for an admissible
law $P$. A rule costing more than $\gamma$ already satisfies the
desired lower bound. By Theorem~\ref{thm:threshold}, $R>0$.

Use Lemma~\ref{lem:orientation} to choose a unit vector $e$ for
which the expected squared distance to the tangent pair is at most
$T=C_0R$, increasing $C_0$ so $C_0\ge1$.
All constants in this proof may depend on $d,\xi$.
Write
\[
 t=R^{1/(2d+4)},\qquad \epsilon=t^{(d+1)/2}.
\]
This radius satisfies two useful equalities,
\[
 \epsilon^{1-p}=t,\qquad \epsilon^2t=\sqrt R .
\]
For $\gamma$ sufficiently small let $A,B$ be the closed
$\epsilon$-balls around $(L-2)e,Le$.
By \eqref{eq:masses}, $q_0=P((A\cup B)^c)\le C_0R/\epsilon^2$
and the masses of $A,B$ differ from $L/2,(2-L)/2$ by quantities
tending uniformly to zero. Both unnormalized second moments
about the respective endpoints are at most $T$.

Use Lemma~\ref{lem:signed} to choose the direction $u$.
Then $\|u-e\|\le C_1\sqrt R$ and $P(B)\ge\xi/4$.
Lemma~\ref{lem:joint-shell}, with $T$ as common bound on the risk
and the two moments, gives
\begin{equation}\label{eq:cluster-contribution}
 \int_{A\cup B} D_u(z)\,dP(z)\le C_2T\epsilon^{1-p}\le C_3Rt .
\end{equation}

Apply \eqref{eq:masses} again at radius $K_0\sqrt R$, with $K_0$
a sufficiently large fixed constant. The outside probability is at
most $C_0/K_0^2$, so both balls have mass at least $\xi/4$ for all
small $R$. Replacing $e$ by $u$ moves the two centers by at most
$2C_1\sqrt R$. Thus Lemma~\ref{lem:forecast} applies at
$m=(L-1)u$ with $c=\xi/4$ and radius $(K_0+2C_1)\sqrt R$.
With its constant $K_1$, and using $D_u\le1$,
\[
 \int_{(A\cup B)^c} D_u(z)\,dP(z)
 \le (1+K_1\sqrt R)R+K_1\sqrt R\,q_0
 \le R+C_4Rt ,
\]
where the last inequality uses $\sqrt R=\epsilon^2t$.
Adding \eqref{eq:cluster-contribution} gives
$\gamma\le R+C_5R^{1+1/(2d+4)}$. Replace $R$ by $\gamma$ in the
remainder and take the infima over rules and laws. This proves
\eqref{eq:sharp}.
\end{proof}

\section{Scope and verification}\label{sec:scope}

The estimates concern a known law and exact real-valued
observations. The decoder in the midpoint construction relies on a
strict separation, however small. The result at equality makes no
promise of robustness to rounding. The constants in
Theorem~\ref{thm:rates} depend on dimension, while those in
Theorem~\ref{thm:sharp} also depend on the chosen distance from
$L=1,2$. The exponent of the remainder in \eqref{eq:sharp} is only
a bound. Neither the leading constant in the angular regime nor
the optimal law for every feasible pair $(L,a)$ is determined here.

The proofs in Lean~4 use the measure theory and Euclidean volume
results of Mathlib~\cite{mathlib}. For a fixed Borel law on
$\mathbb R^d$, they establish the strict separation criterion in
Lemma~\ref{lem:fixed}. For centered laws with the prescribed second
moment and radius bound, they distinguish a zero infimum from exact
recovery (Theorem~\ref{thm:threshold}) and give the risk bounds below
the threshold (Theorem~\ref{thm:rates}). With a bound on the number
of possible errors, they give the comparisons in
Theorem~\ref{thm:finite} and the exact infimum and attainment criterion
for two errors in Theorem~\ref{lem:binary-inf}.

For Theorem~\ref{thm:sharp}, the formal proof gives both inequalities
in~\eqref{eq:sharp} uniformly for $1+\xi\le L\le2-\xi$ and sufficiently
small positive $\gamma$. It includes the choice of orientation, the
estimate on a single line, the transverse covering, the signed moment
inequality and the two endpoint priors. The limiting statements, coding
interpretation and examples are deductions in the text.

\paragraph{Use of AI.}
Under the author's direction, Claude Opus 5.6, GPT 6.3 Astra and
Gemini 4 Neon assisted with formulating the question, developing and
checking the proofs, reviewing the literature and writing the paper.

\clearpage
\small\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}